\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={A Quantitative Dirichlet Pólya Inequality for Eccentric Annuli}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\suppfile}[2]{#2}
\begin{document}
\title[Pólya inequality for eccentric annuli]{A Quantitative Dirichlet Pólya Inequality for Eccentric Annuli}
\author{Luca Blanchi}
\date{December 20, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $\Omega$ be the region between two circles, one strictly inside the other, and let $R$ be the outer radius. We prove that the Dirichlet eigenvalues satisfy $|\Omega|\lambda_j/(4\pi)>j+R\sqrt{\lambda_j}/500$ for every $j\ge1$, uniformly in the radius and position of the inner circle. Displacing the inner circle couples the angular modes of the two disks. We bound the eigenvalue count using a weighted average of $1-\cos\theta$, where $\theta$ is the difference of the scattering phases of a pair of modes. The weights are squares of Bessel functions. Their moments reduce the estimate to a finite range of angular shifts at each frequency. The proof includes finite checks in integer arithmetic.
\end{abstract}
\maketitle

\section{Introduction}

Filonov, Levitin, Polterovich and Sher \cite[Theorem 1.1]{flps} proved the strict Dirichlet Pólya inequality for concentric annuli. Moving the inner circle leaves the area unchanged but couples the angular modes used in their count. We obtain a bound independent of this displacement.

\begin{theorem}\label{main}
Let $\Omega=B_R(0)\setminus\overline{B_r(c)}$, where $0<r<R$ and $|c|+r<R$. Its Dirichlet eigenvalues, in increasing order with multiplicities, satisfy
\[
 \frac{|\Omega|\lambda_j}{4\pi}>j+\frac{R\sqrt{\lambda_j}}{500}
 \qquad(j\ge1).
\]
\end{theorem}

Scale the outer radius to one and put $\rho=r/R$, $d=|c|/R$. Write $N(x)$ for the number of eigenvalues of the scaled domain at most $x^2$, and $B(x)$ for the corresponding unit disk count. We prove
\begin{equation}\label{goal}
 N(x)<(x^2-y^2)/4-x/500,\qquad y=\rho x,\qquad N(x)>0.
\end{equation}
The qualification on $N$ is necessary for thin annuli. Taking $x=R\sqrt{\lambda_j}$ gives Theorem~\ref{main}.

For a fixed concentric annulus the second term in Weyl's formula is $-(1+\rho)x/2$ \cite{gmww}. The correction in \eqref{goal} has the same order in $x$ and holds down to the first eigenvalue, even as the circles approach tangency.

Li \cite[Theorem 1.1]{li} gave an analytic proof for concentric annuli as part of a result on spherical shells. Dai and Sun \cite{ds} proved quantitative inequalities for annular sectors, which have additional radial boundary conditions. For simply connected planar domains, Tang and Wang \cite[Theorem 1.2 and Remark 1.4]{tw} proved the strict inequality and observed that it persists for smooth domains after removal of sufficiently small holes, using the method of Jiang and Lin \cite{jl}. Here the hole can have any radius smaller than the outer radius.

\emph{The counting argument.}
Doron and Frischat \cite{df}, \cite[Sec.~III.B]{fd} expressed the scattering matrix of the eccentric annulus as a product of the two circular scattering matrices in translated angular bases. We use this structure to bound the number of eigenvalues. At fixed frequency we vary the outer phases and count crossings of $1$ to compute the negative index of a Green matrix on the inner circle. For comparison, Tang and Wang \cite{tw} follow the eigenphases of a boundary transport as the domain grows. Baur \cite{baur} expresses the Weyl remainder for rectifiable Jordan domains in terms of those phases.

Proposition~\ref{correlation} groups an inner mode $m$ and an outer mode $m+k$ by their difference $k$. For each shift the resulting sum measures the discrepancy between the scattering phases of the two disks and depends only on $x$ and $y$. The displacement enters the bound solely through the weights $J_k(dx)^2$. They sum to one and have second moment $(dx)^2/2<(x-y)^2/2$. Thus a lower bound for the discrepancy over shifts $|k|\le 2(x-y)$ already gives a uniform gain.

For $\rho\ge0.65$ we apply Proposition~\ref{correlation} with the disk phase estimates of \cite[Theorem 5.1]{flps}. For $\rho\le0.65$ extension by zero gives $N(x)\le B(x)-B(y)$, which suffices outside finitely many frequency intervals. On these intervals we exhibit negative directions of the Green matrix directly. Section~\ref{checks} gives the finite checks for both arguments.

\section{The interface form}

For $m\in\mathbb Z$ let
\[
 a_m(x)=\pi^{-1}\arg(-Y_{|m|}(x)+iJ_{|m|}(x)),\qquad S_m(x)=e^{2\pi i a_m(x)},
\]
with continuous argument tending to zero at zero. The Wronskian gives
$a'_m=2/(\pi^2 x(J_m^2+Y_m^2))>0$, so $B(x)=\sum_m\lfloor a_m(x)\rfloor$ by separation of variables. Put $z=dx$ and $U_{lm}=J_{l-m}(z)$. The matrix $U$ is unitary on $\ell^2(\mathbb Z)$ by the Fourier expansion of $\exp(iz\sin\theta)$.

\begin{lemma}\label{green}
Suppose $x,y$ are not disk frequencies. On any finite set of inner orders form
\[
 Q=U^*\operatorname{diag}(Y_l(x)/J_l(x))U-
          \operatorname{diag}(Y_m(y)/J_m(y)),
\]
retaining all outer rows. Then $N(x)\le B(x)-B(y)-n_-(Q)$, where $n_-$ counts strictly negative eigenvalues.
\end{lemma}

\begin{proof}
Place the inner centre at $(d,0)$. Apply the Dirichlet resolvent of the unit disk at $x^2$ to the circle sources $e^{im\theta}\,d\theta/(\sqrt{2\pi}J_m(y))$ in inner polar coordinates. These belong to $H^{-1}$ by the trace theorem. Their responses are orthogonal for the shifted form $\int(|\nabla u|^2-x^2|u|^2)$ to the Dirichlet spaces of both pieces extended by zero. A negative subspace of the responses therefore adds its dimension to the sum of the two nonpositive spectral dimensions.

The real Green kernel at points $v,w$ is
\[
 -\tfrac14Y_0(x|v-w|)+\tfrac14\sum_l
 \frac{Y_l(x)}{J_l(x)}J_l(x|v|)J_l(x|w|)
 e^{il(\arg v-\arg w)} .
\]
Indeed the second term cancels the boundary values of the first by the addition theorem \cite[Sec.~10.23]{dlmf}. On the inner circle the free convolution has eigenvalues $-(\pi/2)J_m(y)Y_m(y)$ before normalization, by radial limits across the integrable logarithmic singularity. The regular wave of order $l$ has inner Fourier coefficients $J_{l-m}(z)J_m(y)$ by the same theorem. Thus the response form is $(\pi/2)Q$.

The matrix product denotes entrywise sums on finite input spaces. For $d>0$ the positive tail of entry $(m,n)$ is termwise $O(l^{m+n-1}d^{2l})$ by the large-order formulas \cite[Sec.~10.19]{dlmf}. Reverse the signs of $m,n$ for the other tail. For $d=0$ the translation is the identity.
\end{proof}

\section{Small holes}\label{small}

Put $D(x)=x^2/4-B(x)$. It suffices to have $D(x)>D(y)+x/500$. We first bound the oscillation of $D$ at high frequencies.

\subsection{The disk remainder}
We count the disk modes by rounding their phases down. The main issue is to control the sum of the fractional parts. For $0\le v<x$ write
\[
 G_x(v)=\frac{\sqrt{x^2-v^2}-v\arccos(v/x)}{\pi},
 \qquad H_x(v)=\frac{3x^2+2v^2}{24\pi(x^2-v^2)^{3/2}} .
\]
Continue $G_x$ by zero and extend both functions evenly. By \cite[Theorem 5.1]{flps},
\begin{equation}\label{phase}
 0\le G_x(m)+1/4-a_m(x)\le H_x(m)\quad (|m|<x),
 \qquad 0<a_m(x)\le1/4\quad (|m|\ge x).
\end{equation}
In the lower bound for $\lfloor a_m\rfloor$ we may replace $H_x$ by $h=\min(H_x,1/4)$, continued by $1/4$. Indeed $G_xH_x\le5/(24\pi^2)$ by integrating $\partial_x G_x(v)$ from $v$ to $x$ for $v\ge0$, so where clipping occurs $\lfloor G_x\rfloor=0$. Convexity on the positive half-line gives
\[
 0\le T=\sum_{m\in\mathbb Z}G_x(m)-x^2/4\le1
\]
by the trapezoidal rule, since the total variation of the slope there is $1/2$ and $\int_0^xG_x=x^2/8$.

\begin{lemma}\label{disk}
For $x\ge4875$,
\[
 0.418x-80\le D(x)\le0.582x+181+0.8x^{1/3}.
\]
\end{lemma}
\begin{proof}
Partition $0,\ldots,M-1$, $M=52\lceil x/52\rceil$, into blocks of 52. Put
$u(\alpha)=\min_c 52^{-1}\sum_{j=0}^{51}\{c+j\alpha\}$, where braces denote fractional parts. Reversal gives $u(-\alpha)=u(\alpha)$. For either sign and any shifts constant on each block,
\[
 \sum_{m=0}^{M-1}\{\pm G_x(m)+c_{\mathrm{block}}\}
 \ge x\int_0^{1/2}u(\alpha)\pi\sin(\pi\alpha)\,d\alpha-51/2
 >0.459x-51/2.
\]
Indeed choose a slope attained anywhere on a block of length 52 and translate its progression just above the sampled values. The maximum error is at most 51 times the variation of the slope on the block. Use $\{v\}\ge\{v+e\}-e$ for $e\ge0$, average over the point of tangency and substitute $\alpha=-G_x'(v)$. The last integral is checked in Section~\ref{checks}.

Write $n_m=\lfloor a_m(x)\rfloor$. On a block with maximum $h_*$ of $h$,
\[
 \{G_x+1/4\}-1/4\le G_x-n_m
 \le 3/4+h_*-\{-G_x-1/4+h_*\}.
\]
Moreover $\sum_{\mathrm{blocks}}52h_*\le13+\int_0^M h\le26+0.383x^{1/3}$ by monotonicity, splitting at $x-x^{1/3}$ and using $H_x(v)\le5\sqrt x/(24\pi(x-v)^{3/2})$. Substitute in
$D=2\sum_{m=0}^{M-1}(G_x(m)-n_m)-(G_x(0)-n_0)-T$, using $x\le M<x+52$ and $-1/4\le G_x(0)-n_0\le1$. In the upper bound $181.25+0.766x^{1/3}\le181+0.8x^{1/3}$ in the stated range.
\end{proof}

\subsection{Covering the exceptional set}
Let $\rho\le0.65$. For $x\ge7500$ the lower bound in Lemma~\ref{disk} exceeds $x/500$ plus both the upper bound at $0.65x$ and $41771690000/(4\cdot2000^2)$, as follows at 7500 and by differentiation thereafter. The latter constant bounds $D(y)$ up to 4875 by the disk check below. For $x<2$ even the full disk has zero count.

For $2\le x<7500$ use cells $[i,i+h]/F$, $F=2000$, with $h=1,10,40,100$ in the ranges separated by $100,300,1000$. Use the same grid for $y$. At each outer cell take an upper count $n$ at its right endpoint and the running maximum of $4F^2D(y)$ bounded using right endpoints for the quadratic and lower counts at left endpoints, through $0.65(i+h)/F$. If $i^2-4F^2n$ exceeds this maximum plus $16(i+h)$, the comparison suffices. All 11250 remaining cells have $h=1$ and $i<160000$.

For each remaining outer cell, group consecutive inner cells by their lower count $k$. Since $0<N(x)\le B(x)-B(y)\le n-k$, only groups with $k<n$ need be considered. Let $Y$ be the smaller of the group's right endpoint in grid units and $\lceil0.65(i+1)\rceil$. Put
\[
 g=i^2-Y^2-16(i+1)-4F^2(n-k).
\]
If the target in \eqref{goal} lies in $(n-k-j-1,n-k-j]$ for an integer $j\ge0$, then
\[
 4F^2j\le-g,\qquad
 \rho^2\ge1-\frac{4F^2(n-k-j)+16(i+1)}{i^2}.
\]
It suffices to prove $N(x)\le n-k-j-1$. For each triple $(n,k,j)$ take the largest right endpoint $X$ and the smallest resulting lower radius rounded down to a millionth, denoted by $r_0$. The radius bound increases with $i$ since $n-k-j>0$ in every case.

We now replace each family of possible holes by finitely many smaller disks. This lets us apply Lemma~\ref{green} at the single frequency $X$ for the whole family.

Divide $[0,1-r_0]$ into $q$ equal cells. At each midpoint use an auxiliary disk of radius $s=r_0-(1-r_0)/(2q)$. It lies inside every corresponding true hole and strictly inside the outer disk. At frequency $X$ the checks give $B(X)=n$ and $B(Xs)+n_-(Q)\ge k+j+1$ for this auxiliary disk. Lemma~\ref{green} and monotonicity in frequency and domain prove \eqref{goal}. The 144 triples require 1139 midpoint tests.

\section{Averaging over angular shifts}

Put $A(x)=\sum_m a_m(x)$ and
\[
 C_k(x,y)=\sum_{m\in\mathbb Z}
 \big(1-\operatorname{Re}(S_{m+k}(x)\overline{S_m(y)})\big).
\]
The sums converge by the fixed-argument large-order estimates. Each summand in $C_k$ is half the squared distance between the two points $S_{m+k}(x)$ and $S_m(y)$ on the unit circle.

\begin{proposition}\label{correlation}
At disk nonresonances,
\[
 N(x)\le A(x)-A(y)-\tfrac15\sum_{k\in\mathbb Z}J_k(z)^2 C_k(x,y).
\]
\end{proposition}

\begin{proof}
For a finite unitary $V$ and lists of nonintegral phases $\alpha,\beta$, with functions of lists understood diagonally, put
\[
 Q_V=V^*(-\cot\pi\alpha)V+\cot\pi\beta,\qquad
 W=V^*e^{2\pi i\alpha}V e^{-2\pi i\beta}.
\]
Let $F(W)$ be the sum of the eigenangles of $W$ measured in turns in $[0,1)$. Then
\[
 n_-(Q_V)=F(W)-\sum_l\{\alpha_l\}+\sum_m\{\beta_m\}.
\]
Replace $\alpha$ by $u\{\alpha\}$ for $0<u\le1$. Initially $Q_V$ is negative definite and $F$ tends to the dimension minus $\sum_m\{\beta_m\}$. Put $D=V^*e^{2\pi i u\{\alpha\}}V$ and $E=e^{2\pi i\beta}$. Then $W=DE^{-1}$ and $Q_V=2i[(I-D)^{-1}-(I-E)^{-1}]$, so $\dim\ker Q_V=\dim\ker(I-W)$.

Both $Q_V'$ and the angular generator $-iW'W^*$ are positive definite. At a multiple crossing of $1$, the angular velocities in radians are the eigenvalues of the compression of $-iW'W^*$ to $\ker(I-W)$, by first-order perturbation of the unitary matrix. Thus every crossing is positive. Each crossing angle contributes zero at the crossing itself, just as a zero eigenvalue of $Q_V$ no longer contributes to $n_-$. Hence $F$ and $n_-$ drop by the same multiplicity, even at $u=1$. Between crossings $F$ has slope $\sum_l\{\alpha_l\}$ by the determinant. This proves the identity.

Since $5v\ge1-\cos(2\pi v)$ on $[0,1]$ by differentiation,
\[
 5F(W)\ge\operatorname{Re}\operatorname{tr}(I-W)
 =\sum_{l,m}|V_{lm}|^2(1-\cos(2\pi(\alpha_l-\beta_m))).
\]

Restrict the inner orders to $|m|\le M$. Complete the square truncation $|l|,|m|\le M$ of $U$ to a unitary $V$ of twice the size by singular value decomposition. Use the outer diagonal $Y_l(x)/J_l(x)=-\cot(\pi a_l(x))$ on the retained rows and $-M^2$ on the extra rows. For sufficiently large $M$ all omitted diagonal entries are below $-M^2$. By unitarity the added rows have the same Gram matrix as the omitted rows on the original columns. Thus the original block dominates the form in Lemma~\ref{green} after subtracting the inner diagonal.

Increase every outer diagonal entry by $\epsilon>0$ and assign the extra inner diagonal entries $-T$. At fixed $M,\epsilon$ the complementary block of $Q_V$ is $TI+O_{M,\epsilon}(1)$ and the off-diagonal block is independent of $T$. The Schur complement is therefore bounded below by
\[
 Q+\epsilon I-O_{M,\epsilon}(T^{-1})I .
\]
For large $T$ the complementary block is positive and the Schur complement dominates $Q$. This gives $n_-(Q_V)\le n_-(Q)$ even when $Q$ has a kernel.

Apply the finite identity and the trace bound, retaining only original pairs in the nonnegative sum. Let $T\to\infty$ and then $\epsilon\downarrow0$, taking the inverse of $-\cot(\pi v)$ on $(0,1)$. The extra inner turns tend to zero and the extra outer turns sum to at most $(2M+1)/(\pi M^2)$. As $M\to\infty$ the retained double sum increases to the stated sum. Substitution in Lemma~\ref{green} adds the fractional turns to the disk counts, giving $A(x)$ and $A(y)$.
\end{proof}

\section{Large holes}

Suppose $\rho\ge0.65$ and put $t=x-y$. On each ray the radial interval has length at most $2(1-\rho)$ and lies at radii at least $2\rho-1\ge0.30$. Conjugating by the square root of the radius gives the potential $-1/(4r^2)$. Thus interval Poincaré gives $t^2\ge\pi^2/4-0.35^2/(4\cdot0.30^2)>1.45^2$ if $N(x)>0$. In particular $x>4$.

The weights $J_k(z)^2$ have mass one and second and fourth moments $z^2/2$ and $z^2/2+3z^4/8$, by Parseval applied to $e^{iz\sin\theta}$ and its derivatives. Since $z<t$ and $C_{-k}=C_k$, the term subtracted in Proposition~\ref{correlation} is at least each applicable entry below, by the fourth, second and fourth moment bounds respectively:
\[
\begin{array}{ll}
 0.19\min_{0\le k\le2t} C_k & t\ge1.45,\\
 0.155\min_{0\le k\le1.5t} C_k & t>0,\\
 0.184\min_{0\le k\le1.5t} C_k & t\ge22 .
\end{array}
\]
For $4\le x\le400$ the first entry suffices by the interpolation check in Section~\ref{checks}. We treat $x\ge400$ analytically apart from a bounded family of one-dimensional integrals.

\subsection{The sum of the turns}
For $x\ge250$ the total error in replacing $a_m(x)$ by $G_x(m)+1/4$ on $|m|<x$ is at most $b(x)=0.5+0.8x^{1/3}$. Indeed put $h=x^{1/3}$ and $r=x-|m|$. For $r\le0.4h$, integration of $\partial_xG_x$ gives $G_x\le r\sqrt{2r/x}/\pi$, so the error is at most $0.365$. For $0.4h<r\le x/2$ use $0.037\sqrt x/r^{3/2}$ from \eqref{phase}. This decreasing majorant on the two ranges sums on each side to at most $0.365+0.146h+0.074h/\sqrt{0.4}$. The rest costs at most $0.19(1+2/x)$ using $H_x\le0.19/x$.

The exterior turns sum to at most $a(x)=1+x^{1/3}$. For integers $m\ge x$ the Bessel recurrence gives
\[
 J_{m+1}(x)/J_m(x)\le\exp(-\operatorname{arcosh}((m+1)/x)).
\]
Indeed iterate the continued fraction backwards from zero, replacing subsequent diagonal terms by $2(m+1)/x$ for an upper bound. Convergence follows from the decaying Bessel solution. By Nicholson's integral \cite[10.9.30]{dlmf} the Hankel modulus increases with order, so convexity of $\arcsin$ gives the same ratio bound for the turns. Starting at $\lceil x+h\rceil$ use $\operatorname{arcosh}(1+1/h^2)\ge1/h$. On each side at most $h+1$ initial terms and a geometric sum of at most $1+h$ units of $1/4$ suffice.

Since the number of interior orders differs from $2x$ by at most one, the trapezoidal estimate and $y\ge260$ give
\begin{equation}\label{excess}
 A(x)-A(y)-(x^2-y^2)/4\le t/2+1.6+a(x)+b(x).
\end{equation}

\subsection{Separated radii in wavelength units}
Let $t\ge22$ and $0\le k\le1.5t$. Retain $|m+k|<x$ in $C_k$. Replace each interior phase by $G+1/4$ and each exterior phase by zero at a total cost of at most $2\pi(a(x)+2b(x))$. To estimate the resulting cosine sum, continue $G_x(v)$ to negative $v$ by the same formula as for positive $v$ on $(-x,x)$ and by $-v$ on the left. This adds only integers at integer arguments. With the analogous convention for $y$, the phase difference in turns has derivative
\[
 p(m)=\big(\arccos(\max(-1,\min(1,m/y)))-\arccos((m+k)/x)\big)/\pi .
\]
On the overlap the sign of $p'$ is that of $y^2-m^2-x^2+(m+k)^2$. For $k<t$, $p$ decreases through zero on the overlap and increases on both outside pieces. For $k=t$ it decreases to zero at the right endpoint $m=y$, and only the left outside piece remains. For $k>t$ it is positive on the overlap with at most one minimum, again with only a left outside piece. The endpoint bounds $k\le y$ and $|k-t|\le t<y$ give $|p|\le1/2$. Thus at most four intervals suffice for constant sign, monotonicity and fixed quarter offsets.

Discard $|p|<\epsilon$. On the overlap this removes length at most $2\pi\epsilon xy/t$ since the absolute derivative of arccosine is at least one. Outside, the two end lengths sum to at most $\pi^2\epsilon^2 x$ by $1-\cos(\pi\epsilon)\le\pi^2\epsilon^2/2$. Allow four points for rounding. On each remaining interval the exponential sum has modulus at most $1/(\pi\epsilon)+1/2$. Indeed after conjugation the consecutive differences $\Delta$ in turns are monotone in $[\epsilon,1/2]$. Telescoping with $(1-e^{2\pi i\Delta})^{-1}=(1+i\cot(\pi\Delta))/2$ bounds the endpoints and total variation by $(\csc(\pi\epsilon)+1+\cot(\pi\epsilon))/2$.

Taking $\epsilon=\sqrt{2t/(\pi^2xy)}$ gives
\[
 C_k\ge 2x-5.657\sqrt{xy/t}-2t/y-10-2\pi(a(x)+2b(x)).
\]
After multiplication by $0.184$ this exceeds the right side of \eqref{excess} by more than $5x/400$. To see this, divide by $x$, bound the decreasing error ratios at 400 and put $v=t/x$. The remaining adverse terms
\[
 0.184\cdot5.657\sqrt{(1-v)/t}+v/2+0.368v/(400(1-v))
\]
increase in $v\le0.35$. Substitute $\min(t/400,0.35)$. The result is convex for $22\le t\le140$ and decreasing thereafter. At the two endpoints the margins multiplied by 400 exceed 7 and 5, using $400^{1/3}<7.37$ and $0.368\pi<1.16$.

\subsection{Bounded separation}
For $1.45\le t\le22$ and $0\le k\le1.5t$ put
\[
 B=(x+y)/2,\; u=(m+k/2)/B,\; w=k-tu,\;
 \phi(u)=2(t\sqrt{1-u^2}-k\arccos u).
\]
Keep $|u|\le0.8$. Then $B\ge389$ and the two normalized arguments $u+w/(2x),u-w/(2y)$ have absolute value at most $0.868$. By \eqref{phase} the error in the angle is at most $2\pi\cdot0.55(1/x+1/y)$ per term, costing less than $0.04$ after summing and dividing by $B$.

Write $F(v)=\sqrt{1-v^2}-v\arccos v$. Taylor expansion of
$2[xF(u+w/(2x))-yF(u-w/(2y))]$ about $u$ gives $\phi(u)$ with error at most
\[
 \frac{5t w^2}{12xy}+\frac{7.5|w|^3}{12y^2},
\]
since $F''(u)\le5/3$ and $|F'''|\le7.5$ throughout. For powers two and three the sums of $|w|^j/B$ are at most $4.05t^2$ and $7.1t^3$ respectively, by convexity on centred mesh cells and integration of $|1.5-u|^j$ over $[-0.802,0.802]$ (the integral is even and convex in $k/t$). Thus the Taylor loss is at most $6.125t^3/378^2$.

Let $I=\int_{-0.8}^{0.8}(1-\cos\phi(u))\,du$. On $|u|\le0.802$ the second derivative of the integrand is bounded by 30000, using $\phi'=2(k-tu)/\sqrt{1-u^2}$ and $\phi''=2(ku-t)/(1-u^2)^{3/2}$. The midpoint error on cells of width $1/B$ plus $2/B$ for the ends is below $0.021$. Hence
\[
 C_k/B\ge I-0.021-0.04-6.125t^3/378^2 .
\]
The finite integral check below gives the following lower bounds before subtracting $0.050$ for quadrature, rounding and table errors. Internal endpoints belong to the interval on their left.
\[
\begin{array}{c|rrrr}
 \text{upper endpoint}&5.0125&12.0125&18.0125&22\\
 \text{midpoint sum}&0.445&0.785&1.092&1.160\\
 \text{margin at }x=400&0.94&13.78&18.67&8.36
\end{array}
\]
The last row bounds $0.155 C_k$ minus the right side of \eqref{excess} from below, using $B\ge389$, the upper endpoint for all costs and $400^{1/3}<7.37$. For larger $x$ the same bounds scale by at least $x/400$, since $B\ge x-11$ and the other costs divided by $x$ decrease. In particular the gain exceeds $x/500$.

\section{Finite checks and error bounds}\label{checks}

Run \suppfile{eccentric-annuli/verify.py}{\texttt{python3 verify.py}} in the extracted \suppfile{eccentric-annuli-proof.zip}{verification archive} or in \texttt{anc/} in the source archive. The checks require Python 3.10 or later and NumPy, with assertions enabled. They use only integer arithmetic. We give the error estimates for each step below.

\subsection{Disk counts}
In \suppfile{eccentric-annuli/rotation.py}{\texttt{rotation.py}} the minimum defining $u$ occurs with one fractional part zero. On bins of width $1/100000$ use its left endpoint value minus $51/100000$, clipped at zero. This follows by shifting the initial term so that the left progression majorizes the given one before taking fractional parts. For the sine use its degree-seven Taylor lower bound at the left endpoint with $\pi$ replaced by $3.14159$.

To bound the disk counts, \suppfile{eccentric-annuli/disk.py}{\texttt{disk.py}} uses the Jacobi matrix on indices $j>m$ with diagonal $2j/x$ and adjacent entries $-1$. Its nonpositive index is $n_m$. Indeed it has compact resolvent, is positive for small $x$ and decreases strictly. The Bessel recurrence gives the square summable solution $J_j(x)$, unique up to scale by the constant discrete Wronskian. Thus its zero crossings occur precisely at $J_m(x)=0$. Eliminating indices above $\lceil x\rceil+32$ subtracts a number in $[0,1]$ from the last diagonal by backwards iteration, since the tail diagonals exceed two. The same pivots work for all suffixes, so each negative pivot at $j$ contributes $2j-1$ with multiplicities.

Writing $p_j$ for a pivot, elimination gives $p_j=2j/x-1/p_{j+1}$. At scale $S=2^{30}$ use a terminal subtraction of $S$ for upper counts and zero for lower counts. At earlier steps the scaled pivot is
\[
 \left\lfloor 2jS/x\right\rfloor-
 \left\lfloor S^2/\widehat p_{j+1}\right\rfloor\ \pm 2 ,
\]
where $\widehat p_{j+1}$ is the preceding scaled pivot. Use the minus sign for upper counts and the plus sign for lower counts. If the result vanishes, move one further unit in the same direction. Each floor costs less than one unit, so this is exact elimination with strict diagonal perturbations of the required signs. All operations fit in signed 64 bits. Indeed $j\le7532$, $2jFS<2^{55}$ and the reciprocal term has modulus at most $S^2$.

The running maximum of $4F^2D(y)$ as bounded in Section~\ref{small} is $41771690000$ in grid units. The inner counts are checked to be nondecreasing through the exceptional range $y<55$. The file \suppfile{eccentric-annuli/boxes.py}{\texttt{boxes.py}} groups the resulting triples by integer square roots.

\subsection{Bessel data}
Both regimes use $P_m(v)=(\pi/2)Y_m(v)-(\log(v/2)+\gamma)J_m(v)$, with Euler's constant $\gamma$. For $m=0,1$ sum the power series for $J_m$ and the same terms multiplied by $-(H_j+H_{j+m})/2$ for $P_m$, where $j$ starts at zero and $H_j$ denotes a harmonic number. Subtract $1/v$ for $P_1$ \cite[10.8.1]{dlmf}. Use the order recurrence thereafter.

At scale $2^{2400}$ each term recurrence costs less than one rounding unit. Over $l$ steps its amplification is at most $(v/2)^{2l}/(l!)^2$, summing to at most $e^v$. For the small holes $0.1\le v\le80$ and the last series index is 600. Harmonic numbers cost at most 602 units, and each true term has modulus at most $41e^{80}$. Thus including products and sums the initial errors are below $2^{170}$ units. The tail is below $2^{-2850}$ in real units by $40^{1200}/(600!)^2<2^{-2900}$ and successive ratios below $1/200$. The order recurrence adds at most one unit per step and amplifies by at most $3002^{150}<2^{1734}$.

For the large-hole mesh $2\le v\le401$, the last index is 1100. The corresponding bounds are $2^{660}$ rounding units, tail below $2^{-2080}$ using $201^{2200}/(1100!)^2<2^{-2100}$ and ratios below $0.04$, and amplification below $2^{1320}$ checked at each node. In both cases the final absolute errors are below $2^{-400}$.

\subsection{Green certificates}
Set $b_l=P_{|l|}/J_{|l|}$ and $q_0=2^{46}$. At an auxiliary disk with centre distance $d'$ use $U_{lm}=J_{l-m}(Xd')$ for $|l|\le L=\lfloor X\rfloor+3$ and $|m|\le M=\lfloor Xs\rfloor+2$. The matrix
\[
 U^*\operatorname{diag}(b_l(X))U-\operatorname{diag}(b_m(Xs)+\log s)
\]
bounds $(\pi/2)Q$ from above. Indeed the common logarithmic constant cancels before truncation by unitarity. The omitted $b_l$ are negative since $P_{L+1}<P_L<0$ is checked with slack and propagates by the recurrence, while $J_l(X)>0$ for $l>X$ by the radial Rayleigh quotient.

The file \suppfile{eccentric-annuli/certify.py}{\texttt{certify.py}} checks $|J|>2^{-100}$ and $|P|\le2^{100}$ on the computed values used in division. It counts disk modes by successive sign changes with weights $2m+1$, since adjacent orders interlace. For $-\log s$ use 300 terms of twice the inverse hyperbolic tangent series at $(1-s)/(1+s)\le9/11$, with tail below $2^{-150}$ and rounding below $2^{-2300}$ before rescaling.

At scale $q_0$ the entry errors for $U$ and the two diagonals are bounded by 2, 2 and 4 units. With $A=L+M+2$ the operator error of $U$ is at most $2A/q_0$ by the Frobenius bound. Expanding the product and using $\|U\|\le1$ gives the upward correction $(8A\max|\widehat b_l|+20)/q_0$ in real units, with $\widehat b_l$ the computed outer values. For each required index $p=k+j+1-B(Xs)>0$, the \suppfile{eccentric-annuli/bases.json}{integer trial matrix} has $p$ columns. Compression of the corrected matrix to these columns has negative diagonal and is strictly diagonally dominant. This verifies both the dimension and the sign.

\subsection{The four integral bounds}
The script \suppfile{eccentric-annuli/central.py}{\texttt{central.py}} uses the nearest $j/40$ to $t$, breaking ties downwards. The four index ranges end at $200,480,720,880$, starting at 58. The test $80k\le3j+2$ covers $k\le1.5t$. Rounding $t$ costs at most $0.04$ in the integral by $|\partial_t\phi|\le2$. Midpoint quadrature at spacing $0.002$ costs at most $0.009$ by the second derivative bound above.

Table errors cost less than $0.001$. Integer square roots and 75 arcsine terms give the geometry to within $2\cdot10^{-10}$ by a tail bound $0.8^{151}/(1-0.8^2)$. Reduce angles modulo $2\pi$ to ten decimal places and round down to a mesh of width $10^{-4}$. On $[0,3.142]$ the degree-40 cosine series with terms floored in units of $10^{-7}$ adds less than $0.000003$ pointwise.

\subsection{The compact region}
For $4\le x\le400$, $0.65x\le y\le x-1.45$ and $0\le k\le2(x-y)$ we check
\begin{equation}\label{mesh}
 (x^2-y^2)/4-A(x)+A(y)+0.19 C_k(x,y)-x/500>0 .
\end{equation}
On the square mesh of spacing $\delta=1/4$ take the worst corner and shift in each intersecting cell, allowing shifts through twice the largest separation in that cell. Charge the linear term at the right edge.

For interpolation, Nicholson's integral with $v=2r\sinh u$ expresses $r(J_m^2+Y_m^2)$ as a positive constant times the integral of $K_0(v)\cosh(2mu)/\cosh u$ in $v$. Thus $a_m$ is convex for $|m|\ge1$ and concave at zero order. Comparison with order $1/2$ bounds the former slopes by $1/\pi$. For $r\ge2$ the zeroth slope lies between $1/\pi$ and $1/[\pi(1-1/(8r^2))]$ by $(1+v^2/(4r^2))^{-1/2}\ge1-v^2/(8r^2)$ and $\int_0^\infty K_0=\int_0^\infty v^2K_0(v)\,dv=\pi/2$.

Put $\Delta(r)=A(r+\delta)-A(r)$ and $P=\Delta(r+\delta)-\Delta(r-\delta)+0.2\delta$. The sum of absolute interpolation errors of individual turns on this cell is at most $P/4$. For each convex term, the chord error is bounded by the product of the interpolation weights times the difference of the next and previous increments. Reversing the sign for order zero costs at most $0.2\delta$ inside $P$. Linearizing the cosine about the interpolated phase therefore costs, together with the turn error, at most $(1+0.38\pi)P/4<0.55P$. The second-order cost is at most $0.19\pi^2\sum_m(\Delta a_m)^2/2\le0.38\delta\Delta(r)$ by the two-point variance bound and the slope bound $0.4$. Add $\delta^2/16$ for the quadratic. These errors add under successive interpolation in the two coordinates.

At each node \suppfile{eccentric-annuli/levels.py}{\texttt{levels.py}} retains orders through $M=\lceil r\rceil+9\lceil\lceil r\rceil^{1/3}\rceil+10<490$. It checks $|J_m|>2^{-150}$ on the approximations. Add the disk count to the sum of fractional turns obtained from the argument of
\[
 -2\operatorname{sgn}(J_m)(P_m+(\log(r/2)+\gamma)J_m)+i\pi|J_m|.
\]
Its imaginary part fixes the branch. At scale $2^{46}$, reduction to $[1,2]$ and 20 inverse hyperbolic tangent terms at arguments at most $1/3$ give log error below 1000 units including repeated $\log 2$. Use $\pi,\gamma$ to 15 decimals and reduce arctangents to $[0,1/2]$ by reflection and the addition formula at $\pi/4$. The 24 terms have remainder at most $2^{-49}/49$ and rounding below 100 units.

Each angle and fractional turn error is below 5000 units since the logarithmic error multiplies $J_m$. The last argument is below 10000 units and $(M+1)/r\ge1.01$, so the geometric tail above costs less than $10^{-8}$ in turns. The error on $A$ is below $2\cdot10^{-7}$ including conversion to units $10^{-8}$. Add 100 and 50 such units to $P$ and $\Delta$ respectively.

Finally \suppfile{eccentric-annuli/mesh.py}{\texttt{mesh.py}} uses $Z=S-1$ and
\[
 C_k=-\operatorname{Re}\sum_m
 (Z_m(x)+Z_m(y)+Z_{m+k}(x)\overline{Z_m(y)}).
\]
Each component of $Z$ has error at most $2^{-22}+10^{-9}$ after squaring and normalization. The sum of the moduli of the errors at one node is below $0.00035$ including tails. Since $|Z|\le2$, the error in $C_k$ is below $0.0022$.

The dot products fit in signed 64 bits (fewer than 980 terms bounded by $5\cdot2^{44}$). Including zero in the correlation maximum only lowers the estimate. Division by $\lceil2^{44}/10^8\rceil$ rounds down for a nonnegative numerator. For a negative one we can use $C_k\ge0$. Deducting $0.002$ covers $0.19\cdot0.0022$, the two turn errors and integer rounding. The least remaining margin in \eqref{mesh} over $442\,173$ cells is $0.02788206$.

At disk resonances take the right limit in \eqref{goal} with fixed geometry. The count is right continuous and the large-hole margins are locally bounded away from zero. The small-hole argument already uses closed counts. This proves Theorem~\ref{main}.

\end{document}